\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Quartic representations over localisations selected by elliptic orders},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Quartic representations over localisations\\selected by elliptic orders}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct recursive sets of primes using the order of one
elliptic point after reduction. Over the associated rational
localisations a single quartic in four witnesses represents
every computably enumerable subset of the integers after
an affine substitution in the input. Three witnesses suffice
in a totally real cyclotomic tower. Congruences fix the
observations in an integer matrix completion problem.
The nearest integer to a reciprocal elliptic coordinate
supplies the last entry. A quadratic inequality recovers
that integer, and equidistribution along prime indices
gives the converse. Reserving one prime of each selected
denominator lets us change one input at a time.
This gives a family in which every input is soluble but
Zariski density of the solutions is \(\Pi^0_2\)-complete.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
Poonen~\cite{Poonen03} proved undecidability over some
localisations of \(\Z\) at infinite sets of primes, including
a set of density one.
Eisentr\"ager, Everest and Shlapentokh~\cite{EES} studied
complementary subrings of number fields. Our question is
which individual equations can already give undecidability
when the primes are selected by a fixed arithmetic rule.
The rule below uses a matrix, whose size and entries are
determined by one prime. It makes no reference to the input
circuit. The rank-three completion method is related to
Ganz~\cite[Corollary~12.9]{Ganz103}. We give the integer
construction with all observations in \(\{0,1,-1\}\).

The negative result for four natural or five integral
unknowns in Sun and Xie~\cite{SX} concerns different domains.
Our reduction changes the ring. Throughout, \(\Z[S^{-1}]\)
denotes rational numbers whose reduced denominators have
all prime factors in \(S\). Even when \(S\) has density zero,
our construction needs infinitely many inverted primes.

The main representation result is Theorem~\ref{th:lit127}.
We first give the construction with a matrix of valuations
and explain the reduction to plane cubics. Then we change
one matrix entry. For the new rule a single polynomial
works for all programs with a polynomial substitution, and
for a fixed program the input can even be supplied affinely.
This strengthens the form of the reduction over the rings
specified there. The statement about three witnesses requires
a larger ring than the one about four witnesses. The two
rules for the support are distinguished throughout.

Theorem~\ref{th:marks127} controls the answers under further
changes of the ring. Each selected prime affects just one
input among the negative instances, even when arbitrarily
many other selected primes are added. We use the number of
elliptic images to obtain Corollary~\ref{cor:dense127}.
Proposition~\ref{prop:model127} also gives rational
approximation to integral local points after a change at two.

\subsection{The arithmetic rule}
Let \(\ell_1,\ell_2,\ldots\) be the consecutive primes starting
at \(11\). For a rational prime \(p\equiv1\bmod9\) put
\[
 d=v_3(p-1),\qquad
 L(p)_{ij}=v_{\ell_{(i-1)d+j}}\left(\frac{p-1}{p+1}\right)
                  \quad(1\le i,j\le d).
\]
The entries are signed integers. Call \(p\) admissible if
\(p\equiv1\bmod9\) and \(\operatorname{rank}_{\Q} L(p)\le3\).
Take either row of the following table. Here \(F(x,y)=0\)
is the Weierstrass equation used to define the order, and
\(f(X,Y)=0\) is the equation in which we impose congruences.
\[
\begin{array}{c|c|c}
  F(x,y)&P& f(X,Y)\\ \hline
 y^2+y-x^3+x &(0,0)& Y^2+Y-X^3+X\\
 y^2+xy+y-x^3-x^2-9x-13 &(1,4)&
 Y^2+XY-4X^2+Y-X-10X^3
\end{array}
\]
The second row uses
\(100 f(X,Y)=F(1+10X,4+10Y)\). In either row \(P\)
is the origin of the affine \(f\)-coordinates. The identity
of the group is the point at infinity.

For each prime \(q\) of good reduction put
\(t_q=\operatorname{ord}(P\bmod q)\), and write \(\omega\)
for the number of distinct prime divisors. Define
\begin{equation*}
 \begin{split}
 S_0&=\{q:t_q\text{ is an admissible prime}\},\\
 S_1&=S_0\cup\{q:\omega(t_q)\ge3\}.
 \end{split}
\end{equation*}
Bad primes belong to neither set. In particular the sets
are defined separately for the two rows. Write
\(M^+=\bigcup_{a,b\ge0}\Q(\zeta_{2^{a+2}3^{b+1}})^+\).

\begin{restated}{th:lit126}

Both sets in \eqref{eq:sets126f} are recursive. Their
relative natural densities among the primes are zero and
one, respectively. Let \(S_0\subseteq S\subseteq S_1\).
In the first row take \(R=\Z[S^{-1}]\). In the second
take any unital subring \(R\subseteq M^+\) with
\(R\cap\Q=\Z[S^{-1}]\).

There is a polynomial-time reduction from integral
solubility of a system of polynomial equations, given by
integer arithmetic circuits, to solubility in \(R\) of
a single plane cubic
\begin{equation*}
          H(X,Y)=\frac{f(A+DX,B+DY)}{D}=0
\end{equation*}
with \(D>0\) and \(A,B\) ordinary integers. For each row
the reduction works simultaneously for all the indicated
rings. The coefficients of \(H\) are integers. Its projective
closure over \(\Q\) is smooth, and it has a smooth integral
point at every finite prime and a real point.

Every solution is rational. In the original group law the
solutions correspond exactly to a set of positive prime
indices \(p\) for the multiples \([p]P\). This set has a
computable relative natural density among the primes.
It is empty or has positive density, and deciding which
alternative holds is undecidable. All solutions have
nontrivial pairwise coprime common denominators.
\end{restated}

The two cubic equations in the table are used separately.
For the first one, the rank-one group computation is the
usual one for \(37.\mathrm a1\)~\cite{LMFDB}.
For the second, the absence of new points over the indicated
infinite tower is a separate result in the companion
manuscript~\cite{Comp127}. The assertion for quadratics
uses the rank-by-rank reduction proved there as well.
The plane cubic reduction over subrings of \(\Q\) in the
first row uses neither of these companion results.

\begin{example}
For a position indexed by eleven, the index residues
\(2,12,10\bmod121\) force the values \(0,1,-1\),
respectively. For example \(p\equiv10\bmod121\) gives
\(11\mid p+1,\ 121\nmid p+1,\ 11\nmid p-1\).
The index condition is read on a cubic using the denominator
of the abscissa of \([121]P\), without factoring it.
In the padded construction this small prime is assigned
a zero entry.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=large,row sep=large]
 \text{integral circuit}\arrow[r]&
 \text{partial matrix}\arrow[d,"\text{index congruences}"]\\
 \text{a prime index}\arrow[u,"\text{rank at most three}"]&
 \text{a point on a cubic}\arrow[l,"\text{denominators}"]
\end{tikzcd}
\caption{A solution returns a completed matrix. In the other
direction Dirichlet's theorem gives infinitely many indices
for a single completion.}
\end{figure}
\begin{restated}{th:window126}

Fix either row of Theorem~\ref{th:lit126}. For each computable
real \(\delta\in[0,1]\) there is a recursive support \(S(\delta)\)
between \(S_0\) and \(S_1\) such that the following hold.
\begin{enumerate}
\item In every conjugacy class of every finite Galois extension
of \(\Q\), the relative natural density of \(S(\delta)\)
among the unramified primes of that class is \(\delta\).
Both the support and its complement meet each class infinitely
often, including at \(\delta=0,1\).
\item For any recursive \(S(\delta)\subseteq S\subseteq S_1\),
solubility of a single quadratic in any number of variables
is decidable over \(\Z[S^{-1}]\). The same holds over
\(A[S^{-1}]\) for an order \(A\) in any number field.
\item Over \(\Z[S^{-1}]\) for either row, and over
\(A[S^{-1}]\) for finite subfields of \(M^+\) in the
second row, the least number of variables and the least
degree allowing undecidability are two and three. The same
plane cubics attain both bounds.
\end{enumerate}
\end{restated}

Corollary~\ref{cor:lit126} treats the affine quartics.
Theorem~\ref{th:closure126} uses a unit in the profinite
integers to give compatible local points. Corollary~\ref{cor:finite126}
handles arbitrary finite changes in the inverted primes.
The file \path{verification126/lit126.py} gives finite
checks of the matrix identities and the index congruences.
\section{Orders on the first curve}
\subsection{Orders of reduction}
For \(E\colon y^2+y=x^3-x,\ P=(0,0)\), the model is minimal of discriminant \(37\), and
\(E(\Q)=\Z P\) with \(P\) of infinite order~\cite{LMFDB}.
Denote the identity of the projective curve by \(O\).
For a good prime \(q\) put \(t_q=\operatorname{ord}_{E(\F_q)}(P)\).
At such a prime the coordinates of \([n]P\), \(n\ne0\), are both
\(q\)-integral exactly when \(t_q\nmid n\). Indeed reduction lies
outside the affine chart precisely when it equals \(O\). The same
criterion holds at \(37\) with the order taken in the group of smooth
points of the reduction. The partial derivative with respect to \(y\)
at \(P\) is one, so \(P\) and its multiples specialise in that group.
The smooth group has at most \(2\cdot37+1\) points, and the
order of \(P\) in it is greater than one. Write \(t_{37}\) for that order.

We will test only odd indices of absolute value greater than \(100\).
The general primitive divisor theorem of Silverman~\cite[Lemma 9]{Silverman88}
allows finitely many exceptions. For this curve Everest, McLaren and
Ward~\cite[Example 2.7]{EMW} give the stronger odd-index bound of three.
To make explicit both the cutoff we need and the treatment of the bad
prime, we include a proof for the indicated range.

\begin{lemma}\label{lem:primeorders}
Every odd integer \(n>100\) occurs as \(t_q\) for a good prime \(q>5\).
Every sufficiently large integer, of either parity, occurs as such an order.
For any good prime \(p\ge3\), the order of \(P\) modulo \(p^k\), for
\(k\ge1\), is \(t_p p^{b(k)}\). The nondecreasing sequence \(b(k)\)
starts at zero, has increments at most one and takes every nonnegative
integer value. The corresponding moduli can be found by search.
\end{lemma}
\begin{proof}
For a nonzero multiple \(R\) of \(P\) write \(x(R)=a/b\) in reduced
form with \(b>0\), and put \(h(R)=\log\max(|a|,b)\).
The duplication formula is
\[
 x([2]R)=\frac{f(x(R))}{g(x(R))},\qquad
 f(X)=X^4+2X^2-2X+1,\quad g(X)=4X^3-4X+1 .
\]
Put \(M=\max(|a|,b)\). After homogenisation to degree four both
values are bounded by \(9M^4\) in absolute value. The numerator is
at least \(a^4+b^4/2\), by completing the square. It is coprime to
\(b\), so the common divisor of the two values divides
\(|\operatorname{Res}(f,g)|=37^2\) by the resultant identity.
For the last computation use \(f=(g'/4)^2-2Xg\) and
\(\operatorname{disc}(g)=16\cdot37\).
It follows that
\[
 |h([2]R)-4h(R)|\le\log(2\cdot37^2)<9 .
\]
The limit \(\mathcal H(R)=\lim_{k\to\infty}4^{-k}h([2^k]R)\)
therefore differs from \(h(R)\) by at most three.
This is the quadratic canonical height with the normalisation given
by the full logarithmic \(x\)-height~\cite[Chapter VIII]{AEC}.
In particular \(\mathcal H([n]P)=n^2\eta\), where
\(\eta=\mathcal H(P)\). From
\(x([16]P)=480106/4225\) by duplication we get
\(\eta\ge(\log480106-3)/256>1/30\).

Let \(d_n\) be the full denominator of \(x([n]P)\), \(n>0\).
The three real zeros of \(g\) lie respectively in
\((-2,-1),(0,1/2),(1/2,1)\).
Since \((2y+1)^2=g(x)\), the point \(P\) lies on the compact oval,
which is the nonidentity component of \(E(\mathbb R)\).
Thus every odd multiple has \(|x|\le2\). For odd \(n\) this gives
\[
 \eta n^2-3-\log 2\le\log d_n\le\eta n^2+3.
\]

Suppose \(n>100\) is odd and no prime has order \(n\).
For each \(q\mid d_n\) choose a prime \(r\mid n/t_q\).
The points \([n/r]P\) and \([n]P\) both reduce to \(O\).
The local parameter \(-x/y\) has valuation half the denominator
exponent there. For \(q\ge3\) the formal logarithm on the kernel of
reduction preserves positive valuations~\cite[Chapter IV]{AEC}.
For \(q=2\) the multiplier \(r\) is odd, so its linear term alone
determines the valuation. Thus
\(\nu_q(d_n)=\nu_q(d_{n/r})+2\nu_q(r)\) in both cases,
as in the denominator argument of~\cite[\S3]{Poonen03}. It follows that
\[
 d_n\ \bigm|\ n^2\prod_{r\mid n,\ r\ {\rm prime}}d_{n/r}.
\]
Take logarithms. Since \(\sum_{k\ge3}k^{-2}<1/2\) and \(n\) has at
most \(\log n/\log3\) distinct prime factors, we would have
\[
 n^2/60<\eta n^2/2\le 3+\log 2+(2+3/\log3)\log n
       <4+5\log n .
\]
This fails at \(100\) and the difference between the left and right
bounds increases thereafter. The resulting order \(n\) cannot occur
at \(37\) or any prime at most five, by the group sizes.
For general sufficiently large \(n\) the assertion follows directly
from~\cite[Lemma 9]{Silverman88}. A prime occurring in \(d_n\) for the
first time has order \(n\), and each of the excluded primes has a fixed
order. No numerical cutoff for even indices will be needed.

Finally the kernel of reduction from level \(p^{k+1}\) to level \(p^k\)
is killed by \(p\), as is seen by adding the local parameters modulo
\(p^{k+1}\). Thus successive orders stay fixed or increase by a factor
\(p\). A bounded sequence would make a fixed positive multiple of \(P\)
equal to \(O\) at every level and hence over \(\Q_p\), contrary to
infinite order. All the finite orders can be computed in the finite
groups, which proves the search assertion.
\end{proof}

\section[An order test and a matrix of valuations]{Two explicit localisations from an elliptic order and a matrix of valuations}
\label{sec:lit126}

The choice of the inverted primes in this section involves
neither an enumeration of a set nor a chosen universal
Diophantine polynomial. We use a rank condition on a square
matrix attached to a single prime. Its size is allowed to grow.
The input to the equation specifies some entries by congruences.
Completing the other entries amounts to finding a prime in
one of a collection of arithmetic progressions.

The denominator method goes back to Poonen~\cite{Poonen03}.
We use the index congruences of Section~22 of \cite{Comp127}.
The two sets below are given by the same
local rule at every good prime. The rule uses the order of a
reduced point on an elliptic curve. It lies outside the class
of multiplicative order tests in Theorem~660.3 of \cite{Comp127}.

\subsection{The two sets of primes}

Let \(\ell_1,\ell_2,\ldots\) be the consecutive primes starting
at \(11\). For a rational prime \(p\equiv1\bmod9\) put
\[
 d=v_3(p-1),\qquad
 L(p)_{ij}=v_{\ell_{(i-1)d+j}}\left(\frac{p-1}{p+1}\right)
                  \quad(1\le i,j\le d).
\]
The entries are signed integers. Call \(p\) admissible if
\(p\equiv1\bmod9\) and \(\operatorname{rank}_{\Q} L(p)\le3\).
Take either row of the following table. Here \(F(x,y)=0\)
is the Weierstrass equation used to define the order, and
\(f(X,Y)=0\) is the equation in which we impose congruences.
\[
\begin{array}{c|c|c}
  F(x,y)&P& f(X,Y)\\ \hline
 y^2+y-x^3+x &(0,0)& Y^2+Y-X^3+X\\
 y^2+xy+y-x^3-x^2-9x-13 &(1,4)&
 Y^2+XY-4X^2+Y-X-10X^3
\end{array}
\]
The second row uses
\(100 f(X,Y)=F(1+10X,4+10Y)\). In either row \(P\)
is the origin of the affine \(f\)-coordinates. The identity
of the group is the point at infinity.

For each prime \(q\) of good reduction put
\(t_q=\operatorname{ord}(P\bmod q)\), and write \(\omega\)
for the number of distinct prime divisors. Define
\begin{equation}\label{eq:sets126f}
 \begin{split}
 S_0&=\{q:t_q\text{ is an admissible prime}\},\\
 S_1&=S_0\cup\{q:\omega(t_q)\ge3\}.
 \end{split}
\end{equation}
Bad primes belong to neither set. In particular the sets
are defined separately for the two rows. Write
\(M^+=\bigcup_{a,b\ge0}\Q(\zeta_{2^{a+2}3^{b+1}})^+\).

\begin{theorem}\label{th:lit126}
Both sets in \eqref{eq:sets126f} are recursive. Their
relative natural densities among the primes are zero and
one, respectively. Let \(S_0\subseteq S\subseteq S_1\).
In the first row take \(R=\Z[S^{-1}]\). In the second
take any unital subring \(R\subseteq M^+\) with
\(R\cap\Q=\Z[S^{-1}]\).

There is a polynomial-time reduction from integral
solubility of a system of polynomial equations, given by
integer arithmetic circuits, to solubility in \(R\) of
a single plane cubic
\begin{equation}\label{eq:read126f}
          H(X,Y)=\frac{f(A+DX,B+DY)}{D}=0
\end{equation}
with \(D>0\) and \(A,B\) ordinary integers. For each row
the reduction works simultaneously for all the indicated
rings. The coefficients of \(H\) are integers. Its projective
closure over \(\Q\) is smooth, and it has a smooth integral
point at every finite prime and a real point.

Every solution is rational. In the original group law the
solutions correspond exactly to a set of positive prime
indices \(p\) for the multiples \([p]P\). This set has a
computable relative natural density among the primes.
It is empty or has positive density, and deciding which
alternative holds is undecidable. All solutions have
nontrivial pairwise coprime common denominators.
\end{theorem}

The polynomial-time statement concerns the reduction, with
the elliptic curve fixed. In the second row a fixed cutoff
from the primitive divisor theorem is allowed in the algorithm.
We give the cutoff for the first row explicitly. We make no
claim that computing the order \(t_q\) takes deterministic
polynomial time in \(\log q\).

\subsection{The integer completion problem}

We recall the rank-three construction, in a form with
small observations and a distinguished identity minor.
For universality over rings see also the preprint of
Ganz~\cite[Corollary~12.9]{Ganz103}. We include the argument
so that no complexity assertion about matrix completion
is needed as an input.

\begin{lemma}\label{lem:completion126f}
Given an integer arithmetic circuit system, one can
construct in polynomial time a partial square matrix
with prescribed entries in \(\{0,1,-1\}\) whose completion
by integers to rank at most three over \(\Q\) is equivalent
to integral solubility of the system. One may append any
number of prescribed zero rows and columns.
\end{lemma}
\begin{proof}
Use variables for the values at the gates, with equations
\(x_i+x_j=x_k\), \(x_i x_j=x_k\) and prescribed constants
in \(\{0,1,-1\}\). Larger constants use binary doubling
and addition. Prescribe the leading three by three identity
matrix. In any rank-three completion an extra row has three
coordinates in the first three columns, an extra column
has three coordinates in the first three rows, and their
intersection is the dot product. Conversely any such row
and column vectors complete the matrix by dot products.

For each variable prescribe the first coordinate of a row
to be one. Its dot product with a common column
\((0,1,-1)\) is prescribed to be zero, giving
\(R_i=(1,x_i,x_i)\). A constant can now be imposed
directly. The following vectors are forced by prescribing
all their constant entries and the indicated zero products,
in the order shown.
\[
\begin{array}{c|c|c}
 \text{type}&\text{vector}&\text{zero product with}\\ \hline
 \text{column }C_i&(-x_i,1,0)&R_i\\
 \text{column }D_i&(-x_i,0,1)&R_i\\
 \text{row }B_i&(1,1,x_i)&D_i\\
 \text{row }B'_i&(1,0,x_i)&D_i\\
 \text{column }V_i&(0,x_i,-1)&B_i\\
 \text{column }A_i&(x_i,1,-1)&B'_i
\end{array}
\]
For either gate introduce one new row with first coordinate
one and zero dot products with \(C_i,D_k\). Its coordinates
are \((1,x_i,x_k)\). Its dot product with \(A_j\) for
addition or \(V_j\) for multiplication must be zero.
This constructs the required matrix in either direction.
Zero padding makes it square and permits any larger size.
\end{proof}

\subsection{Which indices remain after localisation?}

Use the order computations of Lemma~\ref{lem:primeorders}
in the first row and the proof of Theorem~542.2 of \cite{Comp127}
in the second. In both cases the group over \(\Q\) is
\(\Z P\). For the second row it remains \(\Z P\) over
\(M^+\) by Theorem~542.1 of \cite{Comp127}. At every good prime
\(q\), the original coordinates of \([n]P\), \(n\ne0\), are
integral precisely when \(t_q\nmid n\). At a bad prime the
same statement holds with the order modulo the formal
subgroup, which is greater than one. This order is at most
\(75\) at \(37\) in the first row, and is \(6,12,52\) at
\(2,5,53\), respectively, in the second row.

Fix \(N\ge100\) such that every odd \(m>N\) is \(t_q\)
for a good prime \(q\). We can take \(100\) in the first
row by Lemma~\ref{lem:primeorders}. In the second row use
Silverman's primitive divisor theorem~\cite[Lemma~9]{Silverman88},
enlarging \(N\) past the bad orders. In both cases every
sufficiently large power of two also occurs by that theorem.

Suppose \(n\ne0\) is prime to every prime at most \(N\)
and \(v_3(n-1)=d\) with \(3^d>N+1\). In particular
\(|n|>N\). If \(|n|\) is composite, take a product \(m\)
of two of its prime factors, allowing repetition. A prime
\(q\) with \(t_q=m\) belongs to neither support in
\eqref{eq:sets126f}. Thus \([n]P\) cannot have integral
coordinates outside \(S\). If \(|n|=p\) is prime, a
prime of order \(p\) likewise excludes the point unless
\(p\) is admissible. In that case \(n>0\), since both
\(n\) and \(p\) are one modulo three. Conversely for such
a prime index every denominator prime has order \(p\) and
lies in \(S_0\). This last assertion refers to the original
coordinates. In the second row the division by ten also
requires attention. We will have \(n\equiv1\bmod12\).
Then \([n-1]P\) lies in the formal subgroup at both two
and five. Adding it to the integral \(P\) preserves the
coordinates modulo the respective primes, so the \(f\)-coordinates
are integral there. This translation is valid even if \(P\)
reduces to a singular point. Indeed the addition formula at
an integral point, expanded in the formal parameter of the
other summand at infinity, has integral coefficients and
constant term \(P\). To see integrality use the chord slope
with denominator \(x_{\rm formal}-x(P)\), a unit times
the inverse square of the parameter. The Laurent expansion
therefore has integral coefficients and no negative powers
since translation is regular at the identity over \(\Q\).

\subsection{Reading the prescribed entries with short coefficients}

Pad the matrix of Lemma~\ref{lem:completion126f} to size
\(d\) with \(3^d>N+1\). Place sufficiently many of the
extra zero rows first so that every entry indexed by
\(\ell\le N\) is prescribed zero. The distinguished minor
may move with the rows. A single initial zero row works
once \(d\) is large enough in terms of the fixed \(N\).

We construct pairwise coprime moduli with specified pairs
of residues in the \(f\)-coordinates. We use the following
two facts at good primes \(q\) where the change of model is
invertible. Equality of affine coordinates modulo \(q^h\)
is equality of the corresponding sections in the group
modulo \(q^h\). Also, if \(q^h\) divides the square root
of the reduced denominator of the original abscissa
of \([a]P\), this multiple is zero in that group. Indeed at
a pole of a Weierstrass abscissa the orders of the coordinates
are \(-2j,-3j\), with the formal parameter of order \(j\).
The square root of the denominator is therefore integral.

\paragraph{Small primes and the dimension.}
For each \(l\in\{2,5,7\}\) fix a good prime \(r_l>7\)
with \(t_{r_l}=l^{a_l}\), \(a_l\ge2\), by searching
successively over the primes. Such orders exist and these
primes do not belong to \(S_1\). Prescribe the point \(P\)
modulo \(r_l\). This requires \(n\equiv1\bmod l^{a_l}\).

At three we have \(t_3=7\) and \(5\) in the two rows,
respectively, so \(3\notin S_1\). In both cases
\([t_3]P\) has formal parameter of valuation one.
The two parameters are \(15/8\) and \(33/38\),
respectively, by the calculations cited above. Thus the
order modulo \(3^j\) is \(t_3\,3^{j-1}\), by the formal
logarithm on \(3\Z_3\). At the modulus \(3^{d+2}\)
choose a lift of \(P\bmod 3^{d+1}\) different from
\(P\bmod3^{d+2}\). This is an elementary linear calculation,
as the gradient of \(f\) at the origin has a unit component.
All three lifts are attained by multiples of \(P\) since
the order has tripled. Either nontrivial choice forces
\(v_3(n-1)=d\) and \(n\equiv1\bmod t_3\), and specifies
one residue class for \(n\) modulo \(3^{d+1}\). Together
with the preceding choices this implies \(n\equiv1\bmod12\).
All the conditions on \(n\) are consistent, since \(t_3\)
is either five or seven.

\paragraph{One modulus per observation.}
Fix a constant \(a\ge2\) with \(11^a>N\), taking \(a=2\)
for the first row. For each prescribed entry at \(\ell\),
use the index residue
\[
 c_\ell=
 \begin{cases}
  2 &\text{for }0,\\
  \ell+1 &\text{for }1,\\
  \ell-1 &\text{for }-1 .
 \end{cases}
\]
The congruence \(n\equiv c_\ell\bmod\ell^a\) forces
exactly that signed valuation and makes \(n\) a unit at
\(\ell\). Use as modulus \(D_\ell\) the square root of
the reduced denominator of \(x([\ell^a]P)\), and as residue
the \(f\)-coordinates of \([c_\ell]P\) modulo \(D_\ell\).
Every prime \(q\mid D_\ell\) is good and has order a
positive power of \(\ell\), since the bad orders have
different form. These primes avoid the preceding moduli,
and moduli from different entries are coprime. The changes
of coordinates are invertible there. The residues exist
since \(c_\ell\) is prime to \(\ell\).
The index congruence suffices for equality of the prescribed
residues even at the full powers in \(D_\ell\).
Conversely, at least one \(q\mid D_\ell\) has order
\(\ell^a\), by the choice of \(N\). It is outside \(S_1\).
Therefore the residue requirement after localisation still
forces the entire index congruence. It is immaterial whether
other primes of \(D_\ell\) have been inverted.

\paragraph{A single cubic.}
Take \(D\) to be the product of all the moduli, and combine
the coordinate residues by the Chinese remainder theorem
to get \(A,B\). This gives \(D\mid f(A,B)\).
We may adjust \(B\) by a multiple of \(D\) so that
\(f(X,B)\) has only simple roots. Indeed \(f\) is separable
in \(X\) over \(\Q(Y)\), and its leading coefficient is
constant. Its discriminant thus excludes just a bounded
number of choices.

Every solution of \eqref{eq:read126f} gives an affine
elliptic point, rational by the group calculation, so
\(X,Y\in\Q\). Its index satisfies all the index congruences
by the noninverted primes above. In particular it is prime
to all primes at most \(N\). The preceding argument gives
a positive admissible prime index \(p\), and \(L(p)\)
completes the prescribed matrix.

Conversely take any integral completion of rank at most
three. At each blank with completed value \(z\), prescribe
for \(p\) the residue \(2\bmod\ell\) if \(z=0\), or
\[
      p\equiv\operatorname{sgn}(z)+\ell^{|z|}
                               \pmod{\ell^{|z|+1}}
                         \quad(z\ne0).
\]
These additional conditions are used only to prove existence.
Together with the earlier index congruences they specify
a reduced arithmetic progression. By Dirichlet's theorem
it contains infinitely many primes. Each has \(d=v_3(p-1)\)
and the required matrix, so \([p]P\) gives an \(S_0\)-integral
point in \(f\)-coordinates. At each prime dividing \(D\)
it has the required residues, even before localisation.
This proves solubility for every allowed ring.

In fact the index set consists of precisely all primes in
the prescribed index classes satisfying the rank test.
The rational primes dividing the minimum common denominator
of a solution are exactly the \(q\) with \(t_q=p\).
Indeed these primes cannot divide \(D\), since at every
prime divisor of \(D\) the order is coprime to the index.
No new denominator occurs at \(D\), and all other primes
are covered by the original denominator calculation,
including the check at two and five. There is at least
one \(q\) of order \(p\) for every such index. Consequently
distinct points have nontrivial coprime denominators.

The density assertion about the indices is effective.
At the finitely many blank positions exclude valuations
of absolute value at least \(h\). The excluded primes have
upper relative density at most
\[
                 \sum_{\ell\ {\rm blank}}2/\varphi(\ell^h).
\]
The remaining test involves only a finite set of residue
classes with computable density. Letting \(h\) grow proves
the assertion, and the progression for any one completion
gives strict positivity in the affirmative case.

At a finite prime dividing \(D\) the specified smooth
residue point modulo the appropriate prime power lifts
to a local point of \(f=0\), by Hensel's lemma.
Its image under the inverse affine substitution is
integral and smooth for \(H=0\), since the gradient of
\(H\) is the gradient of \(f\) at the substituted point.
Away from \(D\) the origin of \(f=0\) suffices, including
at bad primes, since \(f_Y(0,0)=1\). It also supplies a
real point. The two projective curves are obtained from
the original elliptic curve by invertible linear changes
of projective coordinates in characteristic zero.

Finally the reduction has polynomial bit cost.
The dimension \(d\) is linear in the circuit size up
to fixed constants. The first \(d^2\) primes starting
at eleven have polynomial size in \(d\) and may be
found by sieving. All indices \(\ell^a,c_\ell\) are
polynomial in \(d\). The coordinate bit lengths up to
these indices are polynomial as well, since the abscissa
height of \([j]P\) is \(O(j^2+1)\) by the canonical
height comparison~\cite[Chapter~VIII]{AEC}, and the
curve equation gives the same bound for the ordinate.
Repeated rational addition with reduction to lowest terms
and the ordinary Chinese remainder algorithm suffice.
In particular no prime factorisation of \(D_\ell\) occurs.
The modulus at three has \(O(d)\) bits and the lift
is computed directly. This proves all the reduction
claims in Theorem~\ref{th:lit126}.

\subsection{The sizes of the two supports}

\begin{proof}[Proof of the support assertions of Theorem~\ref{th:lit126}]
The definition at a good prime uses a finite group,
integer arithmetic and matrix rank. This gives a terminating
membership test. We show that \(\omega(t_q)\le2\) occurs
on a set of density zero. Poonen~\cite[Lemma~9.3]{Poonen03}
uses the number of prime factors of the order of the whole
group. We need divisibility of the order of the specified
point, so we include the argument for the additional translations.

Neither elliptic curve has complex multiplication, since
its \(j\)-invariant is nonintegral. In the first case
\(c_4=48,\ \Delta=37\), and in the second
\(c_4=-431,\ \Delta=-84800\).
For a finite list of sufficiently large distinct primes
\(l\), the joint Galois group on the \(l\)-torsion is
\(\prod_l\mathrm{GL}_2(\F_l)\) by Serre's open image
theorem~\cite{Serre72}. For each \(l\) choose \(Q_l\)
with \([l]Q_l=P\). On the simultaneous division points
the group is the full product of affine groups
\[
                \prod_l \big(\F_l^2\rtimes
                                  \mathrm{GL}_2(\F_l)\big).
\]
Indeed, over the joint torsion field, the translation
subgroup projects at each \(l\) to zero or all of \(\F_l^2\)
by irreducibility. In the zero case the cocycle
\(b(g)=g Q_l-Q_l\) factors through the joint linear
group. Take its central element \(z\) acting as \(2I\)
at \(l\) and trivially elsewhere. Comparing \(b(zg)\)
and \(b(gz)\) gives \(b(g)=(g-1)b(z)\). Then
\(Q_l-b(z)\) is a rational \(l\)-division point of \(P\),
contradicting the free generator property.
Full projections give the whole translation product
because the orders are pairwise coprime.

At each \(l\) require a linear part with distinct eigenvalues
\(1,\lambda\) in \(\F_l^\times\) and a translation outside
the image of the linear part minus the identity. The
fraction satisfying this test is
\[
              \frac{l-2}{(l-1)^2}\left(1-\frac1l\right).
\]
Here there are \(l-2\) conjugacy classes with centralisers
of order \((l-1)^2\). At an unramified good prime different
from \(l\) the test prevents an \(\F_q\)-rational
\(l\)-division point of \(P\bmod q\), by reduction of
the finite \'etale fibre of multiplication by \(l\).
Thus \(l\mid t_q\), since otherwise multiplication by \(l\)
would be invertible in the subgroup generated by the point.

For a fixed list, Chebotarev makes these conjugacy invariant
tests independent with the displayed probabilities. Their
sum \(\mu\) is unbounded as the list grows, and the variance
of their count is at most \(\mu\). For \(\mu>2\) the upper
relative density of \(\omega(t_q)\le2\) is at most
\(\mu/(\mu-2)^2\). This proves both density assertions.
\end{proof}

\subsection{Three and four variables and the quadratic threshold}

\begin{corollary}\label{cor:lit126}
For each \(r\ge3\) and each ring of Theorem~\ref{th:lit126}
the solubility problem is undecidable for smooth
geometrically integral affine quartics in \(r\) variables
with integer coefficients. One may require smooth integral
local points at all finite primes and a real point.
Every variable is essential even under affine linear
changes over \(\overline{\Q}\), and every affirmative
input in the reduction has Zariski dense solutions
already over \(\Z[S_0^{-1}]\).

For either choice of the density-one support \(S_1\), the
problem over \(\Z[S_1^{-1}]\) for a single quadratic in
any number of variables is decidable. Thus the least
number of variables and the least degree allowing a
negative answer there are two and three, simultaneously
attained by \eqref{eq:read126f}. The same thresholds
hold for the second row over every \(A[S_1^{-1}]\)
where \(A\) is an order in a finite subfield of \(M^+\).
\end{corollary}
\begin{proof}
In \eqref{eq:read126f} replace \(Y\) by
\[
               Q(U,V,\mathbf W)=UV+\sum_{i=1}^{r-3}W_i^2 .
\]
One recovers the original points by taking \(U=1\) and
\(\mathbf W=0\), which also preserves local smoothness.
The open subset \(U\ne0\) is the product of the affine cubic
with \(\mathbb G_m\times\mathbb A^{r-3}\), by solving for
\(V\). No component is contained in \(U=0\) since the
polynomial there still has a nonzero cubic coefficient
in \(X\). This proves geometric integrality.
A singular point in characteristic zero would require
the gradient of \(Q\) to vanish, by smoothness of the cubic.
Then \(Q=0\) and \(f(x,B)\) has a multiple root, excluded
in our choice of \(B\). The degree-four part is \(D Q^2\).
Any constant direction annihilating the polynomial must
therefore have zero projection to the variables of the
nondegenerate \(Q\), and the cubic in \(X\) rules out
the remaining direction. For each of the infinitely many
cubic points, take \(U\) in the infinite unit group of
\(\Z[S_0^{-1}]\) and take arbitrary integral \(\mathbf W\).
These points are dense in the indicated product.

For the quadratic assertion, use Proposition~480.2 of \cite{Comp127}
over any number field \(K\), inverting all places above
\(S_1\). The omitted prime ideals have density zero when
ordered by norm. Indeed there are at most \([K:\Q]\) ideals
of degree one per omitted prime, and the higher degree prime
ideals have density zero. Every Frobenius request therefore
has a positive answer outside any prescribed finite set,
by Chebotarev. The nonsquare query for \(b\in K^\times\)
is affirmative precisely when \(b\) is not a square in \(K\),
using the same argument for \(K(\sqrt b)\).
All finite exceptional tests are computable. For an order
pass to the finitely many cosets of an integer multiple of
the maximal order as in Corollary~660.7 of \cite{Comp127}.
Univariate equations are decidable by factorisation and
membership, whereas the cubics above give the lower bounds
on the indicated rings by the Davis--Putnam--Robinson--Matiyasevich
theorem~\cite{DPR,Mat}.
\end{proof}

The supports in \eqref{eq:sets126f} are infinite and the
reduction uses the integer coefficients of a congruence
class as its input. Neither finite localisations nor
polynomial dependence on one original input integer
follow from the result.

\begin{example}
For the consecutive primes \(11,13,\ldots,71\) in a four
by four array, the prime \(79867\) has \(d=4\) and nonzero
entries \(+1,+1,-1\) at the positions of \(17,29,41\),
respectively. These are in distinct rows and columns so the
rank is three. At \(2472931\) the nonzero entries are
\(-1,-1,-1,+1,+1\) at \(11,31,37,43,71\), and the rank
is four. For the first elliptic curve \(D_{11}\) with
\(a=2\) has \(540\) bits. Addition by \([121]P\) leaves
the coordinates of \([2]P,[10]P,[12]P\) unchanged modulo
this whole integer, illustrating all three types of
prescribed entry.
\end{example}
\subsection{The same thresholds at every computable density}

There is a simple way to retain both degree thresholds when
the inverted primes have density zero. The additional primes
can be selected by the leading binary digits of \(q\), followed
by the test \(\omega(t_q)\ge3\). The same construction treats
all intermediate densities.

\begin{theorem}\label{th:window126}
Fix either row of Theorem~\ref{th:lit126}. For each computable
real \(\delta\in[0,1]\) there is a recursive support \(S(\delta)\)
between \(S_0\) and \(S_1\) such that the following hold.
\begin{enumerate}
\item In every conjugacy class of every finite Galois extension
of \(\Q\), the relative natural density of \(S(\delta)\)
among the unramified primes of that class is \(\delta\).
Both the support and its complement meet each class infinitely
often, including at \(\delta=0,1\).
\item For any recursive \(S(\delta)\subseteq S\subseteq S_1\),
solubility of a single quadratic in any number of variables
is decidable over \(\Z[S^{-1}]\). The same holds over
\(A[S^{-1}]\) for an order \(A\) in any number field.
\item Over \(\Z[S^{-1}]\) for either row, and over
\(A[S^{-1}]\) for finite subfields of \(M^+\) in the
second row, the least number of variables and the least
degree allowing undecidability are two and three. The same
plane cubics attain both bounds.
\end{enumerate}
\end{theorem}

\begin{proof}
Take rationals \(d_n\) with \(|d_n-\delta|\le 1/n\),
clipped to \([1/n,1-1/n]\) for \(n\ge3\).
Subdivide \([2^n,2^{n+1})\) into \(n\) equal half-open
intervals, and retain the initial fraction \(d_n\) of each
interval. Denote the union of the retained intervals by
\(\mathcal W\). Define
\[
 S(\delta)= S_0\cup
 \{q\in\mathcal W:q\text{ good},\ \omega(t_q)\ge3\}.
\]
This is recursive. For \(\delta=0\) the explicit choice
\(d_n=1/n\) works.

Fix a Galois extension and a class of proportion \(\kappa>0\).
For this fixed field the unconditional Chebotarev estimate
of Lagarias and Odlyzko~\cite[Theorem~1.3]{LO126} has error
\(O(x\exp(-c\sqrt{\log x}))\) in the count up to \(x\),
where \(c>0\) depends on the field. Any exceptional zero
is fixed and its contribution is absorbed in the error.
Consequently in any subinterval of the block of length
at least \(2^n/n^2\) the class count is
\[
      (\kappa+o(1))\frac{\text{length}}{n\log 2},
\]
uniformly in its endpoints. For the trivial field use the
ordinary prime number theorem with its classical error term.

In these same intervals the primes with \(\omega(t_q)\le2\)
are negligible relative to the prime count. Indeed, first
fix the finite list of auxiliary primes used in the proof
of Theorem~\ref{th:lit126}. Apply the interval estimate in
the corresponding fixed affine extension. The upper limit
of the exceptional proportion is at most
\(\mu/(\mu-2)^2\) for \(\mu>2\), uniformly over the intervals.
Now let the list grow. This argument needs no independence
from the originally prescribed class, since the exceptional
set has proportion tending to zero even among all primes
in each interval.

Both parts of every subdivision interval have the required
length. Thus each eventually contains primes of the given
class with \(\omega(t_q)\ge3\). Those in the retained part
are inverted and those in the other part are omitted.
On complete intervals the relative proportion tends uniformly
to \(\delta\), including the possible contribution from
\(S_0\). A final incomplete interval accounts for at most
\(O(2^n/n^2)\) primes, by applying the estimate to the full
subdivision interval. Summing proves the first assertion.

For a finite Galois extension \(L/K\) of number fields take
a normal closure over \(\Q\) containing \(L\). Lift a desired
element of \(\operatorname{Gal}(L/K)\) to an automorphism
fixing \(K\) in the normal closure. Infinitely many rational
primes in \(S(\delta)\) have a place with this Frobenius.
The place on \(K\) below such a place has residue degree
one since Frobenius fixes \(K\). Thus every required class
over \(K\) occurs above \(S\), even after finite exclusions.
The rank-two and rank-three tests of
Proposition~480.2 of \cite{Comp127} now give the second assertion
exactly as in Corollary~\ref{cor:lit126}, using a quadratic
extension for the nonsquare test. The reductions of
Theorem~\ref{th:lit126} are unchanged. This proves the last
assertion.
\end{proof}

Density zero here refers to the enlarged support \(S(0)\).
This argument leaves open whether the quadratic tests already
terminate on \(S_0\) itself.

\subsection{Rational approximation at every place}

It is natural to test the local integral points against the
closure of the rational points. Even the full collection of
finite-place integrality conditions is compatible with that
closure in the following sense.

\begin{theorem}\label{th:closure126}
For every cubic produced in Theorem~\ref{th:lit126}, whether
the input is affirmative or negative, the following hold.
\begin{enumerate}
\item There is no point over \(\Z\). There is an infinite
computable sequence of rational points with nontrivial
pairwise coprime denominators.
\item There is a computable family of smooth points, integral
at every finite prime and affine at infinity, in the closure
of the diagonal rational points for the product topology on
all completions. One can use any real point in the component
of \(P\) on the original projective curve, other than the
identity, if that real point is computable.
\end{enumerate}
These conclusions also hold on the quartics of
Corollary~\ref{cor:lit126}, using a section of their
projection for the real point.
\end{theorem}

\begin{proof}
Keep the index congruences in the proof of
Theorem~\ref{th:lit126} and forget the rank condition.
The prescribed classes combine into a single unit class
\(a\bmod m\) with \(12\mid m\) and \(a\equiv1\bmod12\).
Every prime in this progression exceeds \(N\).
There are infinitely many such primes, by Dirichlet.
Exactly as in the denominator calculation, the point of
index \(p\) has denominator supported on the nonempty set
of primes \(q\) with \(t_q=p\). This gives the sequence.
An ordinary integral solution would in particular be a
solution over \(\Z[S_0^{-1}]\), and the same calculation
would force a nontrivial denominator.

Choose the element \(\nu\in\widehat{\Z}^{\,\times}\) with
component \(a\) at each prime dividing \(m\) and component
one elsewhere. For each finite prime \(q\), the map
\(n\mapsto[n]P\) extends to \(\widehat{\Z}\) by passage
to finite quotients of the compact group \(E(\Q_q)\),
using the curve of the chosen row. The image of \(\nu\)
lies outside the formal subgroup since the order of \(P\)
modulo that subgroup is greater than one, even at the bad
primes. It thus has integral affine coordinates on the
original model. The congruences at two and five for the
second row and all those used in constructing \(D\)
hold by continuity. Hence the transformed coordinates
are integral. They are smooth modulo \(q\) as well.
At good primes this follows from the invertible model
change and the gradient identity for \(H\). For the
first row at \(37\) every multiple reduces in the smooth
group. For the second row at \(2,5,53\) one needs a
separate observation.

At \(53\) the gradient at \(P\) on the original equation
has entries \(-10,10\), so its multiples reduce in the
smooth group. At \(2,5\) the index is one modulo \(60\).
The orders modulo the formal subgroups are \(6,12\)
respectively. Multiplication by the residue characteristic
takes the first formal subgroup into the second. Thus
\([\nu]P\) is congruent to \(P\) modulo \(4,25\)
respectively in the original coordinates, by the integral
expansion of translation used above. After division by
ten it reduces to the origin of \(f=0\), which is smooth.
The local points are computable to any precision by taking
the order of \(P\) modulo a sufficiently deep formal
subgroup. This order can be found by successive rational
multiples until membership holds, allowing for the valuations
of \(10D\) when changing coordinates.

Any finite list of required local accuracies now holds on
an ordinary progression of indices, obtained by reducing
\(\nu\) modulo a common multiple of \(m\) and these orders.
The step is even. The multiples of the step times \(P\)
are dense in the identity component of the real elliptic
curve, since it is a circle and this point has infinite order.
The indices in the progression are odd, so their real
points are dense in the component containing \(P\).
Choose for example \(P\) itself as real target. This proves
the approximation claim. On the quartics use \(U=1\),
\(\mathbf W=0\), \(V=Y\), which preserves the gradient in
the \(X,V\) coordinates. Projection rules out integral points.
\end{proof}

This is a statement about the product topology. A rational
point used for a finite list may have new denominator primes
outside that list. We make no assertion about density in a
restricted product with integrality imposed outside the list.

\subsection{Changes in the inverted primes}

\begin{corollary}\label{cor:finite126}
Let \(F\) be any finite set of primes. With the same two
choices of ambient ring as in Theorem~\ref{th:lit126},
suppose that
\[
                   S_0\setminus F\subseteq S\subseteq S_1\cup F .
\]
A single computable reduction depending on \(F\) works for
all these supports. The plane cubic and the quartics in
three and four variables remain undecidable, with the
rational approximation property of Theorem~\ref{th:closure126}.
For finite changes to any support \(S(\delta)\) the degree
and variable thresholds of Theorem~\ref{th:window126}
are unchanged.
\end{corollary}

\begin{proof}
Increase the fixed constant \(N\) beyond every order at a
prime of \(F\), including the orders at bad primes. In
padding the matrix use this enlarged \(N\). Instead of
the prime powers in the original coefficient construction,
impose each index condition modulo \(l^e\) at one good
prime \(q>7\) outside \(F\) with \(t_q=l^e>N\), \(e\ge2\).
For \(l=2,5,7\) take the class one and choose \(e\)
sufficiently large. At \(l=3\) use \(e=d+1\) and the
class \(1+3^d\). For matrix entries use \(l=\ell\)
and the classes \(c_\ell\) as before, increasing \(e\)
as necessary. The primitive divisor results and finite
search supply these primes. They are distinct, and none
is inverted. They enforce the exact congruences by using
the coordinates of the indicated multiple modulo \(q\).
The resulting indices still satisfy \(n\equiv1\bmod60\).

All denominator orders used to exclude a composite index
or a nonadmissible prime exceed \(N\), as do the orders
of denominator primes at an affirmative prime index.
Consequently none of those primes belongs to \(F\).
The preceding arguments apply without further change.
The search for primes of prescribed order here need not
have polynomial bit cost. Finally, the Frobenius tests use
infinitely many primes of each class, so finite changes
preserve the quadratic decision algorithm.
\end{proof}

\section[A polynomial input from one real coordinate]{A polynomial input from one real coordinate of an elliptic multiple}
\label{sec:lit127}

The congruences in Section~\ref{sec:lit126} can prescribe a
different partial matrix at each input. To obtain a polynomial
in the original input we fix all those congruences. We leave
one entry of the matrix to be determined by the real point on
the elliptic curve. A parabola through a fixed point reads this
entry. Its tangent there accounts for the degree in the
input, while a congruence on its curvature gives smooth
integral points locally.

Use the second row of Section~\ref{sec:lit126}. In particular
\(P_*=(1,4)\) on \(E_*\), and
\[
 f(x,y)=y^2+(1+x)y-4x^2-x-10x^3,\qquad
 (x_n,y_n)=\frac{[n]P_*-(1,4)}{10}\quad(n\ne0),
\]
where the last subtraction and division are on affine
coordinates. For primes \(p\equiv1\bmod9\), take the matrix
\(L(p)\) of that section with \(d=v_3(p-1)\), replacing just
one entry to form \(L^*(p)\) by the rule
\begin{equation}\label{eq:realentry127f}
 L^*(p)_{dd}=\left\lfloor\frac1{x_p}+\frac12\right\rfloor.
\end{equation}
Indeed \(x_p\ne0\), since the two points above zero in the
\(f\)-coordinates are \(P_*\) and \(-P_*\). This convention also
specifies how ties are resolved. Put
\[
 \begin{aligned}
 S_{\rm a}&=\{q\text{ good}: t_q=p\text{ prime},\quad
               p\equiv1\bmod9,\ \operatorname{rank}_{\Q} L^*(p)\le3\},\\
 S_{\rm b}&=S_{\rm a}\cup\{q\text{ good}:\omega(t_q)\ge3\}.
 \end{aligned}
\]
Here \(t_q\) is the order of \(P_*\) modulo \(q\).
Let \(S_{\rm c}\) be \(S_{\rm a}\) enlarged by those good \(q\)
with \(\omega(t_q)\ge3\) in the first fraction \(1/n\) of
each of the \(n\) equal half-open parts of
\([2^n,2^{n+1})\), \(n\ge3\). None of these three rules uses a
program index, a universal Diophantine polynomial, or an
enumeration of outputs. The matrix still uses unboundedly
many prime valuations. Computing \eqref{eq:realentry127f}
requires only rational arithmetic, with no claimed fast bound.

Write \(K_\infty=\bigcup_{j\ge0}\Q(\zeta_{2^{j+2}})^+\) and
\(M^+=\bigcup_{j,k\ge0}\Q(\zeta_{2^{j+2}3^{k+1}})^+\).
Let \(W_i\), \(i\ge0\), enumerate the computably enumerable
subsets of \(\Z\).

\begin{theorem}\label{th:lit127}
The supports \(S_{\rm a},S_{\rm c},S_{\rm b}\) are recursive,
of relative densities \(0,0,1\) among the primes. Fix
\(S_{\rm c}\subseteq S\subseteq S_{\rm b}\) and a unital
subring \(R\subseteq M^+\) with \(R\cap\Q=\Z[S^{-1}]\).
The following assertions hold simultaneously.
\begin{enumerate}
\item For \(r\ge4\) there is an integer polynomial
\(F_r(m,X,U_1,\ldots,U_{r-1})\) of degree four in \(m\),
degree four in the witnesses and total degree eight.
There is one integer polynomial \(I(i,e)\), and for each
\(i\) a computable affine integer polynomial \(I_i(e)\),
such that for all \(i\ge0\) and \(e\in\mathcal O_{M^+}\)
\[
  e\in W_i
  \quad\Longleftrightarrow\quad F_r(I(i,e),R^r)\ni0
  \quad\Longleftrightarrow\quad F_r(I_i(e),R^r)\ni0 .
\]
The polynomials are independent of \(R,S\). The two input
rules work for every \(r\). The assertion holds also for
\(r=3\) if \(R\) contains
\(\mathcal O_{K_\infty}[S_{\rm c}^{-1}]\).
\item At both kinds of ordinary integer input the affine quartic is smooth
and geometrically integral, with all variables essential
under affine linear changes over \(\overline{\Q}\).
It has a real point and a point over every \(\Z_q\) at
which some partial derivative is a unit. It has no point
over \(\Z\). At affirmative inputs its points are Zariski
dense already over \(\Z[S_{\rm c}^{-1}]\) for \(r\ge4\),
and over \(\mathcal O_{K_\infty}[S_{\rm c}^{-1}]\) for \(r=3\).
\item The polynomial-time reduction to smooth plane cubics
of Theorem~\ref{th:lit126} still works over these rings,
without the extra containment in the ternary assertion.
For recursive \(S\), solubility of a single quadratic in any number of
variables is decidable over \(A[S^{-1}]\) for every number
field order \(A\). In particular the simultaneous thresholds
two variables and degree three hold over \(\Z[S^{-1}]\)
and for such orders in finite subfields of \(M^+\).
\end{enumerate}
\end{theorem}

In part one every input outside \(\Z\) in the indicated
ring of integers is rejected. The equation is evaluated in
\(M^+\) even if the input lies outside \(R\). Input denominators
are not allowed in this assertion.
As in Section~\ref{sec:lit126}, one fixed primitive divisor
cutoff \(N\) for the second curve is allowed in the construction
of the polynomials and reductions. The rules for the three
supports do not require this constant. No uniform procedure
for extracting a cutoff from a variable curve is asserted.

In the first assertion the dependence on \(e\) for fixed
\(i\) can thus have degree four even for signed inputs. In
contrast with Theorem~542.2 of \cite{Comp127}, the positive prime
indices in this construction are selected by a matrix rank
and a real coordinate, without a stage construction of the
support from the sets \(W_i\). We change the rule of
Section~\ref{sec:lit126}. The theorem does not give polynomial
input dependence on its original supports.

\begin{example}
At \(p=163\), \(d=4\), the normalised abscissa has a
\(3145\)-bit numerator in absolute value and a \(3149\)-bit
denominator. One finds
\(15.703511\le 1/x_p<15.703512\), so the new corner is
\(16\). As a separate example for the lifting calculation
below, use
\[
 (A,B,D,C,M)=(18,12,21,3,87451),\qquad m=64.
\]
At \(q=2,3,7\) the ternary polynomial in
\eqref{eq:poly127f} has nonsingular residues
\((0,0,0)\), \((0,1,2)\) and \((0,1,5)\), respectively.
These small congruences illustrate the local argument.
They do not encode the universal system.
\end{example}

\subsection{A fixed set of congruences}

The density calculation of Theorem~\ref{th:lit126} bounds the
density of all primes with \(\omega(t_q)\le2\) by zero,
independently of the test on the prime indices. The proof
of Theorem~\ref{th:window126} therefore gives the stated
densities and shows that \(S_{\rm c}\) meets every ray class
in the sense of Definition~396.1 of \cite{Comp127}. Indeed the retained
intervals already contain infinitely many primes of each
prescribed Frobenius class with \(\omega(t_q)\ge3\).
It also gives the quadratic decision in the theorem.
The same argument permits replacing the initial fraction
by the sequence for any computable density in
Theorem~\ref{th:window126}, with the corresponding change
to \(S_{\rm c}\) throughout.

We specify a computably enumerable set \(\mathcal V\subseteq\Z\)
once, independently of the support. The polynomial
\[
 \pi(i,e)=\big((3i+1)^2+(3e+1)^2\big)^2+(3e+1)^2
\]
is injective on \(\Z^2\). The integer part of the square root
recovers the sum of the two squares, and the signs of the
square roots are specified modulo three. Put
\[
 h(i,e)=2\pi(i,e),\qquad
 h_i(e)=2\big(2^i(2e+1)-1\big)+1 .
\]
Their images have opposite parities, and the second encoding
is injective by the valuation at two. Let \(\mathcal V\)
consist of all
\[
     2^b(2h(i,e)+1),\qquad 2^b(2h_i(e)+1)
       \quad(b,i\ge0,\ e\in W_i).
\]
The odd part of any such integer recovers the encoding, with
its sign. The factor \(2^b\) will allow the size of the input
to be increased after all other constants have been fixed.

By the Davis--Putnam--Robinson--Matiyasevich
theorem~\cite{DPR,Mat}, there is one integer circuit system
whose soluble integer parameters are precisely \(\mathcal V\).
Use Lemma~\ref{lem:completion126f}, treating the parameter
as another variable \(z\). The row \((1,z,z)\) contains an
unprescribed occurrence of \(z\) in the second column of the
identity minor. Permute rows and columns to put that entry
at the bottom right, padding by prescribed zero rows and
columns as necessary. In particular all entries indexed by
primes \(\ell\le N\) are prescribed zero as in
Section~\ref{sec:lit126}. Zero padding can be placed before
the row of \(z\). At a specified value \(m\) of the bottom
right entry there is an integral completion of rank at most
three precisely when \(m\in\mathcal V\). The rest of the
prescribed entries are fixed forever.

Choose the congruences of Section~\ref{sec:lit126} with
the following refinements. For \(l=2\) take \(a_l\ge5\),
and for each prescribed valuation at \(\ell\ge11\) use
just one good prime of exact order \(\ell^a\), where
\(a\ge2\) and \(11^a>N\). This prime exists by the primitive
divisor property there. Only finitely many searches are
needed. At this prime prescribe the same residue of
\([c_\ell]P_*\), with \(c_\ell=2,\ell+1,\ell-1\) for the
entries \(0,1,-1\), respectively. No congruence is imposed
for the bottom right entry. Denote the resulting product of
moduli by \(D\), and the coordinate residues by \(A,B\).
Thus \(D\) is odd and \(D\mid f(A,B)\). The only prime
with exponent greater than one in \(D\) is three, with
exponent \(d+2\).

We record three consequences of these choices.
\begin{enumerate}
\item If \(f(x,y)=0\), \(x\in A+DR\), \(y\in B+DR\),
then the point comes from \([p]P_*\) with \(p\) a positive
prime, \(d=v_3(p-1)\), and \(L^*(p)\) completing the
prescribed entries. Indeed the point is rational by
Theorem~542.1 of \cite{Comp127}, hence both congruences hold
in \(R\cap\Q\). Every prime dividing \(D\) is outside
\(S_{\rm b}\). The small-prime restrictions and the
exclusion by an order equal to a product of two large
primes in Section~\ref{sec:lit126} apply unchanged.
In particular \(x\) has a nontrivial denominator, since
some good prime has order \(p>N\).
\item Conversely, fill the blanks by any rank-three
completion, including an integer \(m\) at the corner.
All entries except this corner can be prescribed on the
prime index by a single reduced progression as before.
On any nonempty real open arc with
\(\lfloor 1/x+1/2\rfloor=m\), infinitely many primes in
that progression give points on the arc. They even have
positive lower relative density among the primes. Indeed \(E_*(\mathbb R)\)
is connected by the negative discriminant and \(P_*\)
has irrational circle coordinate. Vinogradov's theorem
in the form used in \cite[Lemma~6.1]{Poonen03} gives
equidistribution on every reduced progression, by the
finite Fourier expansion of the progression indicator.
The points on this arc have the required congruences
over \(\Z[S_{\rm a}^{-1}]\).
\item All these index progressions give \(x_p,y_p\)
in \(8\Z_2\). Indeed \(p-1\) is a multiple of \(6\cdot16\)
by the congruences at the small primes and at three.
The point \([6]P_*\) belongs to the formal subgroup at
two. Every doubling there increases the parameter valuation
by at least one. Translation back to \(P_*\) preserves
the resulting precision as in Section~\ref{sec:lit126},
and division by ten loses just one power of two.
\end{enumerate}

\subsection{The parabola and its integral lifts}

Choose \(C\ge1\) with
\begin{equation}\label{eq:curvature127f}
                    A-C A^2\equiv B\pmod D .
\end{equation}
For the primes of order \(\ell^a\) attached to the observed
entries, \(A\) is a unit at the corresponding prime.
Indeed \(c_\ell\not\equiv\pm1\bmod\ell^a\), and the only
points over \(x=0\) are the two signs of \(P_*\).
At the auxiliary primes of orders \(2^{a_2},5^{a_5},7^{a_7}\)
the prescribed point is \(P_*\). At three the chosen lift has
\(A,B\equiv0\bmod3^{d+1}\), and the linear part of \(f\)
is \(y-x\), so \(B-A\equiv0\bmod3^{d+2}\). These facts
prove solubility of \eqref{eq:curvature127f} and also
\begin{equation}\label{eq:origin127f}
       q\mid D,\ q\mid A
       \quad\Longrightarrow\quad
       q\mid B,\quad v_q(A^2)>v_q(D).
\end{equation}

Write
\[
  H(X,Y)=\frac{f(A+DX,B+DY)}D,\qquad
  J_C(X)=\frac{A+DX-C(A+DX)^2-B}{D}.
\]
Both are integral polynomials. At every \(q\mid D\)
one has
\[
  H(X,Y)\equiv f(A,B)/D+f_x(A,B)X+f_y(A,B)Y\pmod q
\]
with at least one nonzero linear coefficient. For each
\(q\mid D\) with \(q\nmid A\) and \(f_y(A,B)\ne0\bmod q\),
choose \(C\) in \eqref{eq:curvature127f} so that
\begin{equation}\label{eq:nonzero127f}
              H(0,J_C(0))\ne0\bmod q.
\end{equation}
Indeed replacing \(C\) by \(C+Dk\) changes \(J_C(0)\)
by \(-kA^2\). Only one class of \(k\bmod q\) is excluded,
so the choices can be made simultaneously.
Choose a positive integer \(M\) with
\[
 \begin{gathered}
      DM>16(C+400),\qquad M\equiv3\bmod8,\\
      M\equiv0\bmod q\quad(q\mid D,\ q\nmid A),\qquad
      M\equiv1\bmod q\quad(q\mid D,\ q\mid A).
 \end{gathered}
\]
Additionally take \(M\equiv1\bmod q\) at the odd primes
\(q\le11\) and at \(53\) if they do not divide \(D\).

The promised polynomial is
\begin{equation}\label{eq:poly127f}
 \begin{aligned}
 x&=A+DX,\\
 F_r(m,X,\mathbf U)
     &= H\left(X,J_C(X)+M(mx-1)^2+\sum_{j=1}^{r-1}U_j^2\right).
 \end{aligned}
\end{equation}
The corresponding \(f\)-ordinate is
\[
          y=x-Cx^2+D\left(M(mx-1)^2+\sum_j U_j^2\right).
\]

\paragraph{The real coordinate.}
Suppose \(|m|\ge16(C+1)\). Put
\[
 \begin{gathered}
  g(x)=1+6x+17x^2+40x^3,\qquad
  y_\pm(x)=\frac{-1-x\pm\sqrt{g(x)}}2,\\
  d_m(x,y)=\frac{y-x+Cx^2}{D}-M(mx-1)^2 .
 \end{gathered}
\]
Whenever \(f(x,y)=0\) over the reals one has
\(y-x\le400x^2\). In fact for \(|x|\le1/8\),
\(g(x)>1/16\) and
\[
 y_+(x)-x=\frac{2(2+10x)x^2}{\sqrt{g(x)}+1+3x}
                         \le14x^2 .
\]
For \(|x|\ge1/8\) use
\(\sqrt{g(x)}\le8(1+x^2)\), followed by
\((1+3|x|+8(1+x^2))/2\le400x^2\).
Consequently \(d_m\ge0\) forces \(x\ne0\) and
\begin{equation}\label{eq:arc127f}
                  |1/x-m|\le\sqrt{(C+400)/(DM)}<1/4 .
\end{equation}
On this interval \(|x|<1/8\) and \(Cx^2<1/4\), so the lower
ordinate is excluded by \(y_-(x)-x\le-5/16\).
The upper ordinate at \(x=1/m\) gives \(d_m>0\).

Fix \(b\ge0\) with \(2^b\ge16(C+1)\), now that \(C\)
has been chosen. Set
\[
         I(i,e)=2^b(2h(i,e)+1),\qquad
         I_i(e)=2^b(2h_i(e)+1).
\]
We first check that allowing input from \(\mathcal O_{M^+}\)
introduces no further solutions. For either substitution
\(m\) is a totally real algebraic integer. Any solution
gives a point on \(f\) over \(M^+\), so that \(x,y\) are
rational by Theorem~542.1 of \cite{Comp127}. The bound
\eqref{eq:arc127f} uses no size condition on \(m\), since
its proof is just \(DM(mx-1)^2\le(C+400)x^2\) with
\(x\ne0\). At every real embedding the sum of squares is
nonnegative. Thus all conjugates of \(m\) are in the same
interval of length \(1/2\). If \(m\) were irrational the
absolute discriminant of its minimal polynomial would be
a nonzero integer less than one. Hence \(m\in\Z\).
For \(I_i\) this already gives \(e\in\Z\). For \(I\), the
quantity \(\pi(i,e)\) is a strictly increasing function of
\((3e+1)^2\) on \([0,\infty)\) for fixed \(i\). Therefore
\((3e+1)^2\) has equal values under all embeddings and
is rational. If \(e\) were quadratic and irrational its
two roots would sum to \(-2/3\), impossible for an
algebraic integer. This proves \(e\in\Z\) also in this
case.

At ordinary integer inputs the size condition holds. Any solution
over \(R\) yields the prescribed elliptic point of the first
consequence above. The sum of squares is nonnegative in the
chosen real embedding. Thus \eqref{eq:arc127f} makes the
bottom right entry exactly \(m\). The matrix gives
\(m\in\mathcal V\), hence \(e\in W_i\).

Conversely take the completion for an affirmative input.
Use the second consequence above on a small arc about
\(x=1/m\) on the upper branch with \(d_m>0\).
At each resulting point
\[
 d_m(x_p,y_p)=(y_p-B)/D-J_C((x_p-A)/D)-M(mx_p-1)^2
               \in\Z[S_{\rm a}^{-1}].
\]
By the third consequence and the formula in \(x_p,y_p\)
this number is \(5\bmod8\). Lemma~405.2 of \cite{Comp127}
applied to \(S_{\rm c}\) gives a dense set of lifts by
three squares over the rational localisation, or by two
squares over the indicated real tower. In the latter
case the layer needed for a lift can depend on the number
being represented. For more than three squares, rotate
the triples of coordinates of one lift. More explicitly,
an inverted prime split in \(\Q(i)\) supplies infinitely
many rotations of each coordinate plane as in the proof
of that lemma. Their Zariski closure contains all the
coordinate plane rotation groups, hence the whole special
orthogonal group since their tangent spaces span its Lie
algebra. It acts transitively on the nonzero level over
the algebraic closure. This proves density in each fibre.
Infinitely many such fibres over the elliptic curve give
density on the whole hypersurface, by geometric integrality
proved below. No ordinary integral point is possible since
the corresponding \(x\) has a nontrivial denominator.

\paragraph{Smooth integral points locally.}
At two take \(x=0\), \(\mathbf U=0\) modulo two.
The ordinate \(y\equiv-1\bmod2\) gives a solution.
The derivative in \(X\) of \eqref{eq:poly127f} is
\(f_x(x,y)+f_y(x,y)(1-2Cx+2DMm(mx-1))\),
equal to one modulo two there.

Let \(q\) be an odd prime dividing \(D\).
If \(q\mid A\), the value of \(F_r\) at \(X=0\)
modulo \(q\) is \(M+\sum_j U_j^2\). To see this, expand
\(f(A,A-CA^2+Dv)\) modulo \(qD\) locally at \(q\).
The linear terms give \(Dv\), and all higher terms
vanish by \eqref{eq:origin127f}. Thus the required sum
of squares is nonzero modulo \(q\).
If \(q\nmid A\) and \(f_y(A,B)\ne0\bmod q\), again take
\(X=0\). The target for the squares is nonzero by
\eqref{eq:nonzero127f} and \(q\mid M\). In either case
two squares represent the required nonzero element of
\(\F_q\), with a nonzero derivative in at least one
variable. If \(f_y(A,B)=0\bmod q\), the nonzero
coefficient \(f_x(A,B)\) gives the required solution
and derivative directly.

If \(q\nmid 2DM\), take the point \(x=y=0\) on \(f=0\),
representing \(-M\) by two squares modulo \(q\).
Finally if \(q\mid M\) and \(q\nmid D\), then \(q>11\)
is good and the affine model is invertible there.
The Hasse bound gives more than four affine points
modulo \(q\). At most four satisfy \(y=x-Cx^2\), since
substitution in \(f\) gives a nonzero polynomial of degree
at most four, including when \(C=0\bmod q\).
Choose any other point. If \(f_y\ne0\), represent the
nonzero target by two squares to obtain a unit derivative.
If \(f_y=0\), the \(X\)-derivative is a unit instead.
In all cases Hensel's lemma gives the asserted local point.

\paragraph{Geometry and the binary reduction.}
On \([-1/8,1/8]\), \(y_+''\le g''/(4\sqrt g)\le64\).
Consequently \(d_m(x,y_+(x))\) is strictly concave there.
It is positive at \(1/m\) and negative at the two endpoints
of the interval \(|1/x-m|\le1/4\). Hence it has exactly
two simple zeros. The lower branch gives none by
\eqref{eq:arc127f}. It follows that the quartic
\[
          f(x,x-Cx^2+DM(mx-1)^2)
\]
has two simple real roots, and the other two form a distinct
nonreal conjugate pair. Its leading coefficient is
\((DMm^2-C)^2\ne0\).
At any singular point of \eqref{eq:poly127f}, smoothness
of \(f\) would imply \(f_y\ne0\), so all \(U_j\) would
vanish. This contradicts simplicity of the roots just proved.
Over the geometric function field of \(f=0\), the equation
\(\sum U_j^2=d_m(x,y)\) is geometrically integral since its
homogenisation has rank \(r\ge3\). Monicity in one square
coordinate gives an injection of the affine coordinate ring
into this generic fibre ring. The degree-four part in the
witnesses is a nonzero multiple of the square of a
nondegenerate quadratic form, so no nonzero constant
direction annihilates the polynomial. The degree assertions
follow directly from \eqref{eq:poly127f}.

For the binary reduction, use exactly the full denominator
moduli of Theorem~\ref{th:lit126}, with an extra final row
and column prescribed zero except for the corner, which
is blank. The identity minor remains in the old block.
The rank condition forces the corner to vanish. In the
forward direction add the real condition \(x_p>2\),
an open arc condition possible on \(f=0\), to the index
progression. This forces \eqref{eq:realentry127f} to be zero.
The reverse direction reads the old block. Neither the
extra row and column nor the use of equidistribution in
the existence proof changes the polynomial bit cost of
forming the cubic. This proves Theorem~\ref{th:lit127}.

\subsection{Changing one input by inverting one more prime}
\label{sec:marks127}

One new prime can change exactly one negative input.
We can choose the primes without knowing which inputs are
negative. Write \(z=(j,i,e)\) with \(j\in\{0,1\}\),
\(i\ge0\), \(e\in\Z\), and put \(m_z=I(i,e)\) for \(j=0\)
and \(m_z=I_i(e)\) for \(j=1\). These integers are nonzero
and pairwise distinct. Put \(\mathcal A=\{(j,i,e):e\in W_i\}\).

\begin{theorem}\label{th:marks127}
Fix any computable \(\delta\in[0,1]\).
There are a recursive set \(B_\delta\) of primes and a
computable increasing sequence of primes \(q_k\notin B_\delta\),
with a computable labelling \(z_k\) in which each input
occurs infinitely often, such that the following assertions
hold. For \(\mathcal J\subseteq\Z_{\ge1}\) put
\[
           S_{\mathcal J}=B_\delta\cup\{q_k:k\in\mathcal J\}.
\]
For every \(\mathcal J\), simultaneously for \(r\ge4\) over
\(R=\Z[S_{\mathcal J}^{-1}]\) and \(r\ge3\) over
\(R=\mathcal O_{K_\infty}[S_{\mathcal J}^{-1}]\), we have
\begin{equation}\label{eq:marks127}
 F_r(m_z,R^r)\ni0
       \quad\Longleftrightarrow\quad
 z\in\mathcal A\ \text{or}\ 
       (\exists k\in\mathcal J)\ z_k=z .
\end{equation}
For \(z\notin\mathcal A\) the number of distinct elliptic
images is exactly \(\#\{k\in\mathcal J:z_k=z\}\). Each
such fibre contains a Zariski dense set of \(R\)-points.
In particular, to make \(n\) distinct negative inputs
affirmative one needs exactly \(n\) additions from the sequence.

Every \(S_{\mathcal J}\) has relative natural density
\(\delta\) in each Frobenius class of every finite Galois
extension of \(\Q\). Both sides meet every class infinitely
often. One can require \(q_k>2^{2^k}\), or any larger
computable lower bounds. Moreover, if \(S_{\rm c}(\delta)\)
denotes the window version of \(S_{\rm c}\), one can arrange
\begin{equation}\label{eq:thin127}
 S_{\rm c}(\delta)\subseteq B_\delta,\qquad
 \sum_{q\in S_{\mathcal J}\setminus S_{\rm c}(\delta)}
        \frac{(\log q)^{1/3}}{q^{2/3}\log\log(16q)}<\infty .
\end{equation}
The same polynomial-time reduction to plane cubics works
for all \(\mathcal J\). If \(\mathcal J\) is recursive,
\(S_{\mathcal J}\) is recursive and the quadratic decision
result of Theorem~\ref{th:lit127} holds.
\end{theorem}

\begin{proof}
Fix a computable list of the labels with infinite repetitions.
Recall that the two last coordinates of the parameter row
\((1,z',z')\) in the identity columns must agree in every
completion of rank at most three. One is the corner. The
other is a blank indexed by some prime \(\ell>N\).
Impose in addition the index class \(p=2\bmod\ell\),
which forces zero in this other position. The combined index
progression remains reduced. For the label \(z_k\), use
the real arc from the proof of Theorem~\ref{th:lit127} where
\(d_{m_{z_k}}>0\) and the corner is \(m_{z_k}\). Thus the
matrix has rank greater than three regardless of the program.
There are a positive proportion of such primes in each
sufficiently large dyadic interval, relative to the primes
there, by equidistribution. A smaller open subarc would also
suffice. The conditions on a candidate are decidable by
rational arithmetic, using \(d_{m_{z_k}}>0\) and the index
congruences. Indeed positivity already forces the corner.

For such a prime \(p\), let \(\mathcal D(p)\) consist of
the prime divisors of the denominator of the original
abscissa of \([p]P_*\). For \(p>N\) in the progression this
is a nonempty finite set of good primes \(q\) with \(t_q=p\),
and contains all such primes. These sets are disjoint for
different \(p\) and are disjoint from \(S_{\rm c}(\delta)\).
Also \(p\le\#E_*(\F_q)\le 2q+1\), the last bound following
by counting at most two ordinates at each abscissa.
We give a sparsity argument so that even the cost of adding
all but one prime of \(\mathcal D(p)\) can be controlled.

Let \(w(q)\) be the summand in \eqref{eq:thin127}.
For \(P<p\le2P\) the denominator has logarithm \(O(P^2)\)
by the canonical height estimate~\cite[Chapter~VIII]{AEC}.
Fix a label and set \(L=P^3/\log P\).
For \(q>L\) the sum of \(w(q)\) in any one set
\(\mathcal D(p)\) is \(O(P^2w(L)/\log L)\), since
\(w(x)/\log x\) decreases there. This is
\(O(1/\log\log P)\). For \(q\le L\) sum over all candidate
indices at once. By disjointness and partial summation
over the primes this costs
\[
        \ll\frac{L^{1/3}}{(\log L)^{2/3}\log\log L}
        \ll\frac P{\log P\log\log P}.
\]
There are \(\gg_z P/\log P\) candidates. Hence the mean
total cost for this fixed label tends to zero.

At step \(k\) search for an increasing index \(p_k\)
satisfying the conditions above and
\[
           \sum_{q\in\mathcal D(p_k)}w(q)<2^{-k},
\]
with the least prime in the set exceeding the prescribed
bound and all primes in earlier sets. This terminates by the
mean estimate and \(q\ge(p-1)/2\). For effectivity we may
use rational upper approximations with total error at most
\(2^{-k-2}\). Factorisation of an explicit integer suffices
to find the whole set, with no time bound required.
Put
\[
  q_k=\min\mathcal D(p_k),\qquad
  B_\delta=S_{\rm c}(\delta)\cup
       \bigcup_{k\ge1}\big(\mathcal D(p_k)\setminus\{q_k\}\big).
\]
The increasing minima give the recursion claims. Summing the
geometric series proves \eqref{eq:thin127}.
The density and infinitude assertions follow from the
window construction, as none of the new primes has
\(\omega(t_q)\ge3\).

Every witness still gives a rational elliptic point by
Theorem~542.1 of \cite{Comp127}. All primes dividing \(D\) remain
uninverted, since their orders are five or proper prime
powers. The congruences on the index are unchanged. As before,
for a composite absolute index the product of two prime
factors occurs as an order, excluding the point even in
the enlarged ring. For a prime absolute index \(p\), a
negative sign would give \(p\equiv-1\bmod9\), and no
prime of order \(p\) would be inverted. Thus the index is
a positive prime. Its whole set \(\mathcal D(p)\) must
be inverted, already by the denominator of \(x\).
If the rank is at most three we recover \(z\in\mathcal A\)
as before. Otherwise necessarily \(p=p_k\) with
\(k\in\mathcal J\). The bound \eqref{eq:arc127f} and the
choice of \(p_k\) force \(m_z=m_{z_k}\), hence \(z=z_k\).

Conversely the original positive solutions persist. At an
added \(p_k\) with \(k\in\mathcal J\), the index congruences
give the prescribed affine coordinates over the enlarged
localisation. The target for the squares is positive and
still five modulo eight. Apply Lemma~405.2 of \cite{Comp127} and
the rotation argument above to obtain a dense fibre.
The points \([p_k]P_*\) are distinct because \(P_*\) has
infinite order. This proves all the counting assertions.

Finally let \(d_0\) be the fixed matrix size in the quartic
construction. Pad the binary reduction to a dimension
strictly greater than \(d_0\) before using the extra corner.
The primes added here have orders \(p_k\) with
\(v_3(p_k-1)=d_0\). Thus they cannot provide an extra prime
index at the new dimension. The primes of exact order
\(\ell^a\), \(a\ge2\), used to enforce the observations
also remain uninverted. This proves the reduction uniformly.
The quadratic algorithm only needs recursiveness and the
ray class property, which the enlarged sets retain.
\end{proof}

\begin{corollary}\label{cor:dense127}
For any such density there is a single recursive support
from Theorem~\ref{th:marks127} and a fixed affine input
rule for which every integer input gives a soluble quartic,
but Zariski density of its solutions is
\(\Pi^0_2\)-complete. This holds for the same rings and
numbers of witnesses as in \eqref{eq:marks127}. In addition,
one can keep the original universal representation with
the other input rule.
\end{corollary}
\begin{proof}
Take \(i_0\) for the empty set. Use only labels
\((1,i_0,e)\) for additions. For each \(e\in\Z\) let \(V_e\)
be a uniformly enumerable set, using a standard enumeration
of all computably enumerable sets for \(e\ge0\) and the
empty set for negative \(e\). On reaching \(k\) with this
label, add \(q_k\) if the number of previous additions for
this label is less than one plus the number of distinct
outputs of \(V_e\) in the first \(k\) steps. This is a
finite simulation. Infinite repetition gives exactly
\(1+\#V_e\) elliptic images. For finitely many images the
closure is the union of that many distinct geometrically
integral quadrics of dimension \(r-2\). Infinitely many
dense fibres give density in the whole hypersurface,
since a proper closed subset has only finitely many
components of dimension \(r-2\). The other labels are
unchanged. In particular this is an affine family in
\(m=I_{i_0}(e)\) with the degree in the witnesses fixed.

For clarity, infinitude is expressed by requiring, for
every \(n\), a stage with at least \(n\) distinct outputs.
Conversely, for a computable predicate \(P\) and fixed
input \(x\), enumerate \(n\) as soon as witnesses to
\(P(x,j,t)\) have been found for all \(0\le j\le n\),
allowing different \(t\)'s. The output is infinite exactly
when \(\forall j\,\exists t\,P(x,j,t)\). This effective
construction gives completeness under many-one reductions.
\end{proof}

In the same way every computably enumerable superset of
\(\mathcal A\) occurs as the answer set for some recursive
\(S_{\mathcal J}\). Add \(q_k\) if the enumeration of the
superset has printed \(z_k\) by step \(k\).
This assertion concerns the added primes. The original
matrix rule in Theorem~\ref{th:lit127} is independent of
such enumerations.

\subsection{Exact denominators and simultaneous approximation}

At two, integral approximations to a prescribed family
require some care. For an index in the prescribed
progression, \(x_p,y_p\in8\Z_2\).
The original polynomial then has even partial derivatives
at its integral lifts, although the separate local point
above with \(y\equiv-1\bmod2\) has a unit derivative.
We use a different integral model. Fix \(c_0\in\Z\) with
\(A+Dc_0\equiv0\bmod4\) and set
\begin{equation}\label{eq:model127}
 \widetilde F_r(m,X',\mathbf V)=
 \tfrac14 F_r(m,c_0+4X',1+2V_1,2V_2,\ldots,2V_{r-1}).
\end{equation}

\begin{proposition}\label{prop:model127}
For \(r\ge4\) this integral polynomial has all the
representation and counting conclusions above over
rational localisations. For every tagged input, including
a negative one, it has the following two properties.
\begin{enumerate}
\item It has a computable sequence of rational points with
pairwise coprime, nontrivial common denominators exactly
\(a_p^2\), where \(a_p^2\) is the denominator of the original
elliptic abscissa at the corresponding prime index \(p\).
\item It has a computable family of local points, integral
with a unit derivative at every finite place, lying in the
product closure of rational points. The approximating
sequence may again be required to have pairwise coprime
nontrivial common denominators.
\end{enumerate}
The two sequences need not coincide.
\end{proposition}
\begin{proof}
After substitution, \(x\) vanishes modulo four as a
polynomial and so does \(y\), since \(M+1\equiv0\bmod4\).
As \(D\) is odd and \(F_r\) is integral, division by four
is exact coefficientwise. The derivative in \(V_1\) is
\((1+2V_1)f_y(x,y)\), odd at all integral points at two.
The affine substitution preserves the geometry in
characteristic zero and is invertible at every odd prime.

Ignore the rank test and take any prime index in the
prescribed progression on the open arc with \(d_m>0\).
Its normalised coordinates \(x_p,y_p\) have denominators
\(a_p^2,a_p^3\), since the primes in \(\mathcal D(p)\)
avoid \(10D\) and the index congruences give integrality
at two and five. The quotients \((x_p-A)/D,(y_p-B)/D\)
retain these denominators. Hence \(a_p^4d_m\) is a
positive integer congruent to five modulo eight. By the
three-square theorem it is a sum of three squares. Exactly
one is odd. Put the odd coordinate first, divide the three
coordinates by \(a_p^2\), and take zero in the remaining
positions. The inverse change in \eqref{eq:model127}
introduces no new prime in the denominator by these
parities and \(x_p\equiv0\bmod4\) in \(\Z_2\).
The denominator of \(X'\) is exactly \(a_p^2\).
Different primes \(p\) give disjoint \(\mathcal D(p)\),
proving the first assertion.

In particular every positive fibre used in the existence
proofs still has a lift whenever all its denominator primes
are inverted. For density, use powers of the rotations in
the preceding proof reducing to the identity modulo two.
They still give infinite groups on every coordinate plane,
and preserve the parity conditions. The reverse implication
and the bound on the possible images follow by substitution.
Thus all the stated tests over the rational localisations
remain valid.

For the approximation claim, use the profinite unit of
the proof of Theorem~\ref{th:closure126} with the current
reduced progression, dropping all conditions on the rank.
It gives integral local coordinates \((x,y)\) satisfying
the congruences at \(D\), with a smooth reduction on
\(f=0\) at every prime. At two these coordinates are in
\(8\Z_2\). At each odd \(q\), \(d_m\) is integral and is
a sum of three squares modulo \(q\) with a nonzero vector.
Indeed two squares represent any nonzero target, and for
zero use \(1\) and a representation of \(-1\).
This lifts to \(\Z_q\). If \(f_y\) is a unit some square
coordinate gives a unit derivative, and otherwise \(f_x\)
is a unit. At two take \(U_1=\sqrt{d_m-4}\), \(U_2=2\)
and the rest zero, with the root congruent to one modulo
four. The derivative calculation above now applies.
At infinity take the upper ordinate at \(x=1/m\) and
a real lift. All these targets are computable.

For finitely many places and prescribed precisions choose
a prime \(p\) approximating the base targets. The finite
conditions are a reduced progression by continuity at the
profinite unit, and the real condition is an open subarc
where \(d_m>0\). Prime equidistribution as above gives such
indices. The nonzero square vectors at the targets allow
nearby vectors on this new level by local continuity of
a square root at a nonzero square, including at two.
The new sphere has a rational point by the first part.
It satisfies weak approximation by stereographic projection,
using density of the parametrised open in each local sphere.
Thus one rational lift approximates all requested targets.
An exhaustive search with strict open tolerances also makes
this choice computable. At each step include the primes
of earlier denominators in the finite list and require
integrality there. Increasing the list and the precisions
proves the second assertion. Extra denominator primes may
occur outside the current list.
\end{proof}

\paragraph{Finite checks.} The scripts \path{verification127/lit127.py} and \path{verification127/markers127.py} in \cite{Comp127} check the arithmetic examples of this section.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}